\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,amsmath}
\usepackage[a4paper,textwidth=138mm,textheight=217mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor}
\definecolor{inklink}{RGB}{15,70,111}
\usepackage[unicode,colorlinks,linkcolor=inklink,citecolor=inklink,urlcolor=inklink,bookmarksopen=true,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Unconditional bases for the first uncountable Bernoulli product},pdfsubject={The Enflo--Rosenthal embedding problem},pdfauthor={Ziqian Wang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathcal F}
\newcommand{\HH}{\mathcal H}
\newcommand{\U}{\mathcal U}
\newcommand{\dd}{\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\Dstar}{D_{\!*}}
\newcommand{\Br}{\mathcal B_\rho}
\newcommand{\vol}[1]{\textbf{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\begin{document}
\title[Unconditional bases on the first uncountable cube]{Unconditional bases for the first uncountable Bernoulli product}
\author[Ziqian Wang]{Ziqian Wang}
\address{Xiamen University}\email{480267967@qq.com}\urladdr{https://orcid.org/0009-0008-0082-2502}
\date{}
\begin{abstract}
We construct a single orthogonal family of real cylinder functions on the
product of $\aleph_1$ fair two-point spaces which is an unconditional
basis of every real and complex $L_p$ on this product, $1<p<\infty$.
This disproves the conjecture of Enflo and Rosenthal that a nonseparable
$L_p$ of a finite measure, $p\ne2$ in this range, cannot embed in a space
with an unconditional basis. Each new sign multiplies a Haar system on
its predecessors, ordered by an ordinal distance. Under all these orders
a nonconstant Walsh character has at most two possible last coordinates.
For each fixed character the alternative last coordinate can occur at only one radius. This gives a dimension-free
square function estimate at exponent two. A simultaneous maximal inequality
for martingales on finite forests and a doubling argument give the full
range of exponents.
\end{abstract}
\maketitle

\section{Introduction}

For a set $I$ let $\Omega_I=\{-1,1\}^I$ with the product probability
measure of independent fair signs $r_a(x)=x_a$. Write $\omega_1$ for
the first uncountable ordinal. By an unconditional basis indexed by
a set $J$ we mean a family for which every vector has a unique norm
expansion along the directed set of finite subsets of $J$.

\begin{theorem}\label{th:main}
There exists a family $\mathcal B$ of real cylinder functions on
$\Omega_{\omega_1}$, bounded in modulus by one and pairwise orthogonal
in $L_2$, with the following property. For every $1<p<\infty$ and
$\mathbb K=\mathbb R$ or $\mathbb C$, the same family is an unconditional
basis of $L_p(\Omega_{\omega_1};\mathbb K)$. In particular every $f$ in
this space has the unique expansion
\begin{equation}\label{eq:expansion}
 f=\sum_{h\in\mathcal B}\frac{\int f h\,\dd\PP}{\int h^2\,\dd\PP}\,h
\end{equation}
in the norm topology, with the sum directed by all finite subsets.
The probability space is atomless and these spaces have density character
exactly $\aleph_1$.
\end{theorem}

For a finite measure $\mu$ and $1<p<\infty$, $p\ne 2$, Enflo and
Rosenthal \cite[Theorem~1.1]{ER} proved that if
$\operatorname{dens}L_p(\mu)\ge\aleph_\omega$, then $L_p(\mu)$ does
not embed isomorphically into any Banach space with an unconditional
basis. In the introduction and immediately after their theorem they
proposed that nonseparability alone should suffice.

\begin{cor}\label{cor:embedding}
For each $1<p<\infty$, $p\ne2$, there exists a finite measure $\mu$ for
which $L_p(\mu)$ is nonseparable and embeds isometrically onto a Banach
space with an unconditional basis.
\end{cor}
\begin{proof}
Take the probability measure of Theorem~\ref{th:main} and the identity
operator.
\end{proof}

For fixed $p$, the existence of an example in the isomorphic version of
Corollary~\ref{cor:embedding} is precisely the negation of the proposed
extension. This is the affirmative possibility in Problem~1.1 of
Rodr\'iguez \cite{Rod}. The original theorem at high density precludes a
universal affirmative answer. In
Section~\ref{sec:applications} we give the reduction of the existence
question to the first uncountable cube.

Popov \cite[Problem~6, p.~237]{Pop} asks for a basis on this cube.
Having a basis on the cube suffices for the embedding question. No
converse from a subspace embedding to a basis is needed. We obtain the
basis for the entire range $1<p<\infty$, including the Hilbert space
case, and thus settle the part of Problem~6 with $1<p<\infty$, $p\ne2$.
We make no assertion here at the endpoint $p=1$. Problem~7 in the
same paper concerns two bases with equal unconditional constants on
a separable pair of spaces. Takeyama \cite{Tak} has reported a solution
of that problem. We recover the implication from Problem~6 by a short
restriction argument, following Popov \cite[Theorem~8]{Pop}.

\subsection*{The construction}
Use an ordinal distance $\rho$ as specified in Section~\ref{sec:orders}. For every
$b<\omega_1$ list the predecessors of $b$ in increasing order of $\rho(\cdot,b)$. Let
$\HH_b$ be the ordinary dyadic Haar system for this list, including the constant function.
The required family is
\begin{equation}\label{eq:basis}
             \Br=\{1\}\ \cup\ \bigcup_{b<\omega_1} r_b\HH_b .
\end{equation}
Our argument proves unconditionality for every distance with the stated properties. In
particular the family does not depend on $p$.

The ordering varies with $b$. A countably infinite ordinal need not
have order type $\omega$, whereas an infinite subset of the positive
integers always does. The new order therefore gives each predecessor
a finite past. The difficulty is to compare many different orders of
the same signs at once.

To see why a uniform one-column estimate is insufficient, take $m$ common bits (written as
$0,1$) and $m$ later centers. Suppose the $j$th order reveals bit $j$ last among the common
bits. Let $P_j$ average that bit and let $f_j$ be the indicator of the point having
precisely bit $j$ equal to one. Then
\[
 P_j f_j=\tfrac12(\one_{\{0\}}+f_j),\qquad
 \frac{\E(\sum_j|P_j f_j|^2)^2}{\E(\sum_j|f_j|^2)^2}
          =\frac{m+1}{16}.
\]
On functions of the common bits these projections agree with the conditional means
immediately before revealing bit $j$ in the respective orders. The outer comparison in
Section~\ref{sec:four} then rules out a uniform bound on the corresponding simultaneous
Haar projections for arbitrary orders. These orders are not required to come from an
ordinal distance.

\subsection*{The analytic step}
On a finite ordered cube let $D_{a,b}$ be the martingale difference
at the revelation of $a$ in order $b$, as defined in
Section~\ref{sec:orders}. The estimate we need takes a maximum separately
for each difference. In fact it holds for lists of inputs.

\begin{theorem}\label{th:difference}
For $1<q<\infty$, on every finite ordered cube with a distance satisfying
the hypotheses of Section~\ref{sec:orders}, and for every finite list of
real or complex functions $g_i$,
\begin{equation}\label{eq:strongcommon}
 \Big\|\Big(\sum_{i,a}\max_b|D_{a,b}g_i|^2\Big)^{1/2}\Big\|_q
 \le B_q\Big\|\Big(\sum_i|g_i-\E g_i|^2\Big)^{1/2}\Big\|_q .
\end{equation}
Here $B_q$ depends only on $q$. In particular the choice of $b$ may
depend on $i$, $a$ and the point of the cube.
\end{theorem}

A nonempty Walsh frequency $C$ has at most two possible last coordinates.
One is $c=\max C$. The other, when it occurs, is the unique member
$a$ of $C\setminus\{c\}$ farthest from $c$ in the ordinal distance.
Its contribution can occur only at radius $\rho(a,c)$. This allows
the passage from a fixed radius to all radii without counting the radii.

Sections~\ref{sec:orders} and~\ref{sec:four} give a short proof at
$p=4$, using $B_2=6$. For a proof of the counterexample at this exponent
alone one can pass directly from there to Section~\ref{sec:conclusion}.
Sections~\ref{sec:forests} and~\ref{sec:doubling} establish the simultaneous
forest estimate and the induction in $p$. Section~\ref{sec:conclusion}
completes Theorem~\ref{th:main}. Section~\ref{sec:many} proves the full
Theorem~\ref{th:difference}. Appendix~\ref{sec:construction} constructs
the distance in ZFC. Appendix~\ref{sec:chains} gives a second argument
at $q=2$, yielding $B_2^2\le9221/600$ for a suitable choice of $B_2$
and a real $L_4$ coefficient bound of $200$.

\section{Orders, Haar functions and the finite model}\label{sec:orders}

We need the following properties on a linearly ordered set $I$. On ordered pairs $a<b$ the
values $\rho(a,b)$ are positive integers. They are distinct as $a$ varies with $b$ fixed.
For $a<c<b$ one has
\begin{equation}\label{eq:rho}
\begin{split}
 \rho(a,b)&\le\max\{\rho(a,c),\rho(c,b)\},\\
 \rho(a,c)&\le\max\{\rho(a,b),\rho(c,b)\}.
\end{split}
\end{equation}
Such functions exist on $\omega_1$, by Todor\v cevi\'c \cite[Definition 3.2.1 and Lemma
3.2.2]{Tod} in the form recorded in \cite[Definition 3.1 and Proposition 3.2]{HRST}. We
call such a distance \emph{admissible}. A direct construction,
requiring only countability of the proper initial segments of $\omega_1$,
is given in Appendix~\ref{sec:construction}. We set $\rho(b,b)=0$. For $n\ge0$ write
\[
 F_n(b)=\{a\le b:\rho(a,b)\le n\},
 \qquad F_n^-(b)=F_n(b)\setminus\{b\}.
\]
These sets are finite. Two consequences used throughout are
\begin{align}
 a\in F_n(b)&\ \Longrightarrow\
 F_n(b)\cap(-\infty,a]=F_n(a), \label{eq:coherence}\\
 a<c<b,\quad \rho(a,b)>\rho(c,b)&\ \Longrightarrow\
 \rho(a,c)=\rho(a,b). \label{eq:exact}
\end{align}
Indeed, if $x<a<b$ and $\rho(a,b)\le n$, the two inequalities
identify the conditions $\rho(x,a)\le n$ and $\rho(x,b)\le n$.
In \eqref{eq:exact}, the first inequality forces
$\rho(a,c)\ge\rho(a,b)$ and the second gives the reverse bound. All these properties
persist on restriction to any subset of the ordered set.

For $a<b$ let $P(a,b)=F^-_{\rho(a,b)-1}(b)$. Besides $r_b$, the functions in column $b$ of
\eqref{eq:basis} are precisely
\begin{equation}\label{eq:atom}
       r_b r_a \one_{\{x|_{P(a,b)}=y\}},
       \qquad a<b,\qquad y\in\{-1,1\}^{P(a,b)} .
\end{equation}
In particular there are only finitely many bits in each atom condition.
The Haar system used here consists of $1$ and the functions in
\eqref{eq:atom} with the common factor $r_b$ removed. We use no
normalizing factors. None of these functions is zero in $L_p$.

\subsection*{Finite cubes}
From now through Section~\ref{sec:doubling}, $X$ is a nonempty finite linearly ordered set
with such a distance. For $A\subseteq X$ let $E_A$ be conditional expectation retaining the
coordinates in $A$. On the Walsh character $W_C=\prod_{a\in C} r_a$ it acts by
\[
 E_AW_C=\one_{\{C\subseteq A\}}W_C,
 \qquad E_AE_B=E_{A\cap B}.
\]
The characters form an orthonormal basis, since the expectation of
a nonempty product of distinct signs vanishes and there are $2^{|X|}$
characters. The empty character is the constant one. We first prove the estimates for real
scalars. Throughout, $\E$
denotes expectation with respect to the ambient probability measure.
Constants denoted by $C_q$ can change from line to line and depend
only on the indicated exponent.

For each $b\in X$ order \emph{all} coordinates by first taking those below $b$ in
increasing $\rho(\cdot,b)$ and then taking $b$ and its successors in the original order.
Write $D_{a,b}$ for the martingale difference when $a$ is revealed in this order. If $A$ is
the set of previously revealed coordinates, this is $E_{A\cup\{a\}}-E_A$. Thus $A=P(a,b)$
if $a<b$, and
we extend the notation by $P(a,b)=\{x:x<a\}$ when $a\ge b$. The difference $D_{a,b}$ selects the frequencies
whose last coordinate in the new order is $a$. Let $D_a$ denote the difference in the
original order. The latter order is obtained by taking the least center.

If $f$ is real, the two values of $E_{A\cup\{a\}}f$ above a fixed
assignment on $A$ have average $E_Af$. Their deviations from the
average are opposite. Thus $D_{a,b}f=r_a h$ with $h$ depending only
on $A$. Expanding $h$ into indicators of assignments on $A$ gives
the corresponding Haar expansion of this difference.

\subsection*{Two levels of square functions}
Take a finite list of centers $b_i$ with repetitions allowed, and arbitrary functions $f_i$
on the common cube. Put
\begin{equation}\label{eq:FS}
 F^2=\sum_i f_i^2,\qquad
 S^2=\sum_i\left((\E f_i)^2+\sum_{a\in X}(D_{a,b_i}f_i)^2\right).
\end{equation}
Both $F$ and $S$ are nonnegative. A predictable transform in the $i$th column multiplies
the mean by a scalar of modulus at most one and multiplies each difference by a function of
the previously revealed bits, bounded in modulus by one. Such a transform decreases the
corresponding square function pointwise. The transforms include all independent sign
changes of individual Haar atoms. Indeed for fixed $a<b$ exactly one assignment $y$ in
\eqref{eq:atom} is active at each point. The inner difference then equals a single
coefficient times $r_a$.

On the finite cube any polynomial in the proposed system can be written as
\begin{equation}\label{eq:outer}
      Z=k+\sum_{b\in X} r_b f_b,\qquad f_b
      \text{ depends only on the coordinates below }b .
\end{equation}
These are the original-order differences of $Z$ and its mean. The outer square function is
$(k^2+\sum_b f_b^2)^{1/2}$. Taking the inner square functions of the $f_b$ in their own
orders, and adding $k^2$ under the square root, gives a function unchanged by every sign
change in \eqref{eq:atom} and of $k$ and the individual signs $r_b$. Thus a uniform comparison of the two
functions in \eqref{eq:FS} suffices, first for the single outer order and then for the list
of inner orders. The scalar $k$ is permitted as one more constant component.
More precisely, if the comparisons in both directions have constants
$C_{\rm out}$ and $C_{\rm in}$, respectively, then for any real
coefficient contraction $Z\mapsto Z'$ we have
\[
  \|Z'\|_p\le C_{\rm out}\|F'\|_p
    \le C_{\rm out} C_{\rm in}\|S'\|_p
    \le C_{\rm out} C_{\rm in}\|S\|_p
    \le (C_{\rm out} C_{\rm in})^2\|Z\|_p .
\]
Here $F$ is the outer square function and $S$ is the square function
of the inner list including $k$.

\section{The two possible last coordinates}\label{sec:four}

\begin{lemma}[A fixed forest]\label{lem:fixed}
For a finite rooted forest on $X$, let $A(v)$ be the ancestors of $v$ including $v$. For
$1<r<\infty$,
\[
       \Big\|\max_v |E_{A(v)}h|\Big\|_r
       \le \left(\frac{r}{r-1}\right)^2 \norm h_r .
\]
One may include the empty path and all strict ancestor paths in the maximum.
\end{lemma}
\begin{proof}
Attach a virtual root. Choose arbitrary orders among the children of every vertex,
including the root. Perform two depth-first preorder traversals, reversing every sibling
order for the second traversal, and omit the virtual root from the lists. The two initial
segments through $v$ have intersection $A(v)$. Indeed, ancestors precede $v$ in both lists,
descendants follow it in both, and incomparable vertices are separated in opposite ways at
the first split. A strict path ends at the parent or is empty.

Write $M_i h=\max_A E_A|h|$ over the initial segments of list $i$, including the empty
segment. For initial segments $A,B$ in the first and second lists,
\[
 |E_{A\cap B} h|\le E_A E_B |h|\le M_1(M_2 h).
\] Twice applying Doob's maximal inequality proves the assertion.
Recall the short proof on any finite filtration. For a nonnegative
terminal value $h$ and the maximum $M$ of its conditional means,
partition $\{M>\lambda\}$ according to the first crossing. Integrating
the conditional mean on each crossing event gives
$\lambda\PP(M>\lambda)\le\E[h\one_{\{M>\lambda\}}]$.
Integration against $r\lambda^{r-2}\dd\lambda$ and H\"older give
$\E M^r\le r(r-1)^{-1}\norm h_r\norm M_r^{r-1}$, as required.
\end{proof}

By \eqref{eq:coherence}, at a fixed radius $n$ the balls $F_n(v)$ are exactly such paths.
The parent of $v$ is the largest member of $F_n^-(v)$ when it exists. The assertion about
paths follows by induction from
$F_n(v)=F_n(u)\cup\{v\}$ when $u$ is this parent. We use the lemma
at one fixed radius at a time.

\begin{prop}\label{prop:common}
Define the common difference square function by
\[
          \Dstar g=\left(\sum_a\max_{b\in X}|D_{a,b}g|^2\right)^{1/2}.
\]
Then $\norm{\Dstar g}_2\le6\norm{g-\E g}_2$, uniformly in $X$ and $\rho$.
\end{prop}

\begin{proof}
\emph{The original maximum.}
We show that a nonempty frequency $C$ has at most two possible last coordinates. Write
$c=\max C$ in the original order. If $c\ge b$, it is also last in column $b$. If $c<b$, a
point $u<c$ satisfies
\begin{equation}\label{eq:diag}
      \rho(u,b)<\rho(c,b)\quad\Longleftrightarrow\quad
      \rho(u,c)\le\rho(c,b).
\end{equation}
The reverse implication uses distinctness in column $b$ to make the inequality strict.

Split $D_{a,b}g=U_{a,b}+V_{a,b}$ according as the original maximum of the selected
frequency equals $a$ or exceeds $a$. By \eqref{eq:diag},
\begin{equation}\label{eq:U}
 U_{a,b}=
 \begin{cases}
 D_a g,& b\le a,\\
 E_{F_{\rho(a,b)}(a)} D_a g,& a<b .
 \end{cases}
\end{equation}
The balls here are nested with center $a$. Hence
\[
 \sum_a \E\max_b |U_{a,b}|^2
       \le 4\sum_a\norm{D_ag}_2^2=4\norm{g-\E g}_2^2 .
\]

\emph{The other possible last coordinate.}
For $a<c$, let $g_{c,a}$ be the Walsh block formed by all $C$ with maximum $c$ for which
$a$ is the farthest member of $C\setminus\{c\}$ from $c$, in the sense of $\rho$. These
blocks partition the nonsingleton nonempty frequencies. For $n\ge1$ set
\begin{equation}\label{eq:H}
 H_{a,n}=\sum_{\substack{c>a\\\rho(a,c)=n}} r_a g_{c,a}.
\end{equation}
Every frequency in the summand at $c$ contains $c$ and lies in $F_{n-1}(c)$. Multiplying by
$r_a$ has deleted its farthest predecessor.

We claim that $V_{a,b}=0$ if $b\le a$, and that for $a<b$ and $n=\rho(a,b)$,
\begin{equation}\label{eq:V}
       V_{a,b}=r_a E_{F^-_{n-1}(b)} H_{a,n}.
\end{equation}
Indeed a frequency contributing to $V_{a,b}$ has $a<c<b$ and $\rho(c,b)<n$.
Equation~\eqref{eq:exact} gives $\rho(a,c)=n$. All the other members apart from $a$ lie in
$F_{n-1}(c)$ by \eqref{eq:coherence}, making $a$ the unique farthest predecessor.
Conversely, the summand at $c$ in \eqref{eq:H} survives the projection in \eqref{eq:V}
precisely when $c\in F^-_{n-1}(b)$. In that case the entire set $F_{n-1}(c)$ lies in
$F^-_{n-1}(b)$, and restoring $a$ makes it last. The strict path in \eqref{eq:V} excludes
$c=b$, which would otherwise
give an extra term. For example, take the single frequency $\{a,b\}$.
Its last coordinate in column $b$ is $b$. After multiplication by
$r_a$ it becomes the singleton $\{b\}$, which the closed path would
retain.

\emph{Summation over the radii.} For fixed $a$ and any given $b>a$
only the index $n=\rho(a,b)$ occurs. The square of the maximum over
$b$ is therefore at most the sum over $n$ of the squares of the
individual maxima.

Lemma~\ref{lem:fixed} now yields
\begin{align*}
 \sum_a \E\max_b|V_{a,b}|^2
 &\le \sum_{a,n} \E\max_b |E_{F^-_{n-1}(b)} H_{a,n}|^2\\
 &\le 16 \sum_{a,n}\norm{H_{a,n}}_2^2
 =16\sum_{a<c}\norm{g_{c,a}}_2^2
 \le16\norm{g-\E g}_2^2.
\end{align*}
Only radii which occur as distances are needed. The equality uses orthogonality
\emph{within} each $(a,n)$ and the partition of the original blocks. No orthogonality
between $H_{a,n}$ and $H_{a',n'}$ is required. Adding the two bounds in $L_2(\ell_2)$ gives
$2+4=6$.
\end{proof}

\subsection*{Returning to the terminal values}
We use the common maximum to compare the square functions even though
the orders in the different components need not agree.

\begin{lemma}[Terminal-value identity]\label{lem:terminal}
For the list in \eqref{eq:FS} and any real test function $g$,
\begin{equation}\label{eq:identity}
 \E[g(F^2-S^2)]
 =2\E\sum_i f_i\sum_a(D_{a,b_i}f_i)(D_{a,b_i}g).
\end{equation}
In particular, with $2<p<\infty$ and $q=p/(p-2)$, an estimate
$\norm{\Dstar g}_q\le K\norm g_q$ implies
\begin{equation}\label{eq:compare}
 \begin{aligned}
 \norm{F^2-S^2}_{p/2}&\le 2K\norm F_p\norm S_p,\\
 \max(\norm F_p,\norm S_p)&\le
 (K+\sqrt{K^2+1})\min(\norm F_p,\norm S_p).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
For one column write $u$ for the conditional mean just before revealing $a$ and
$d=D_{a,b_i}f_i$. Telescoping the square through this step contributes $2ud+d^2$. In
$\E[gud]$ we can replace $g$ by $D_{a,b_i}g$ because $ud$ is a martingale difference at
that step. Now $d$ and $D_{a,b_i}g$ are both $r_a$ times functions of the past. Their
product is past-measurable, so we can replace $u$ by the terminal value $f_i$ under the
expectation. Summing proves \eqref{eq:identity}.

Apply Cauchy--Schwarz first to the sum over $a$, then to the sum over $i$. The absolute
value of the expression within the expectation on the right, including the factor two, is
bounded by $2FS\Dstar g$. H\"older's inequality and duality give the first estimate in
\eqref{eq:compare}. The second follows by solving
$\abs{\norm F_p^2-\norm S_p^2}\le2K\norm F_p\norm S_p$.
\end{proof}

\subsection*{The counterexample at four}
For $p=4$ Proposition~\ref{prop:common} gives $K=6$. For the outer comparison all
differences use a single order. In the Cauchy--Schwarz step we may therefore replace
$\Dstar g$ by the ordinary square function of the differences in that order. Its $L_2$
bound is $1$ by orthogonality, so the outer comparison uses $K=1$. Consequently the
comparisons for \eqref{eq:outer} have constants $1+\sqrt2$ and $6+\sqrt{37}$. On going from
$Z$ to its two successive square functions and returning with changed signs we get the
uniform sign bound
\begin{equation}\label{eq:K4}
                 \big[(1+\sqrt2)(6+\sqrt{37})\big]^2 .
\end{equation}
The density argument of Section~\ref{sec:conclusion} finishes the nonembedding
counterexample already at this exponent. Only the separate maxima in the definition of
$\Dstar$ entered this proof.

\begin{remark}[The order in a countable model]\label{rem:countable}
For $I=\mathbb N$ and $\rho(a,b)=a+1$ when $a<b$, all the orders are
the original one. Thus both comparisons have $K=1$ at $p=4$, giving
a sign bound $(1+\sqrt2)^4<34$. The blocks are those in the display
of \cite[Section~3.4]{Pop}, up to signs and normalization. In using
the terminology of that section it matters which way the Haar matrix
acts. To see this, let $H$ have as its rows the values of the normalized
Haar basis on $m$ bits, divided by $2^{m/2}$. Write
$\psi_s=2^{m/2}r_{m+1}\one_{\{x|_{\{1,\ldots,m\}}=s\}}$.
Indexing signs here from $1$, the $L_2$-normalized block is $H\psi$ with first member $r_{m+1}$. Each member of
$H^{\mathsf T}\psi$ is supported on just $m+1$ of the $2^m$ atoms of $\sigma(r_1,\dots,r_m)$,
since the constant and precisely one nonconstant Haar function at each
of the $m$ levels are nonzero at a given point. The distinction is visible already for $m=2$. All our
assertions concern the explicit functions \eqref{eq:atom}.
\end{remark}

\section{A vector estimate for maxima on forests}\label{sec:forests}

We prove the estimate which allows the passage from $4$ to larger exponents. The obstacle
is that each radius gives a different forest. Inside
one forest the increments will be adapted to the ancestor paths.
Across the forests we have only a common order in which the signs
are exposed. The sum of the energies over \emph{all} vertices will
allow us to use that common order.

A forest on $X$ is compatible with the given linear order if ancestors precede descendants.
Write $u\preceq v$ when $u$ is on the path ending at $v$, including $v$. For each forest
let $d_v=r_v h_v$, where $h_v$ depends only on strict ancestors, and put
\[
     Z_v=\sum_{u\preceq v}d_u,\qquad
     M=\max_v |Z_v|,\qquad T=\sum_v h_v^2.
\]
The energy $T$ counts all vertices. The forest may have any finite number of components.

\begin{lemma}[Small energy]\label{lem:tree-small}
For $d>0$ and $\eps>0$,
\begin{equation}\label{eq:small}
   \PP\{M\ge d,\ T\le\eps^2d^2\}\le16e\,\eps^2 .
\end{equation}
\end{lemma}

\begin{proof}
Let $Y=\max(\{0\}\cup\{Z_v:v\in X\})$. On the empty forest take $M=Y=0$. Define
\[
 A=\E e^{-T},\qquad B=\E(e^{-T}\one_{\{Y\ge d\}}),\qquad
 U(z)=2z+z^2 .
\]
Allow arbitrary real $d$ and set $d_+=\max(d,0)$. We claim
\begin{equation}\label{eq:bellman}
              d_+^2 U(B)\le16(1-A).
\end{equation}
We induct on the total number of vertices. The empty forest and nonpositive thresholds are
immediate.

In both induction steps assume $d>0$.

\emph{Several roots.} Split the components into two nonempty forests.
Their path sums and energies depend on disjoint sets of signs. Independence gives
$A=A_1A_2$ and $B=A_2B_1+A_1B_2-B_1B_2$. Since $0\le B_i\le A_i\le1$,
\[
 B^2\le (A_2B_1+A_1B_2)^2
      \le A_2B_1^2+A_1B_2^2+2B_1B_2 .
\]
The last term cancels the cross term in $2B$. Thus
$U(B)\le A_2U(B_1)+A_1U(B_2)$, and the induction hypothesis suffices because
$A_2(1-A_1)+A_1(1-A_2)\le1-A_1A_2$.

\emph{A single root.} For a single root $v$ write its increment as $r_v h$. Conditional on
$r_v$ the remaining forest has thresholds $d-h$ and $d+h$, respectively, with data
$(A_+,B_+)$ and $(A_-,B_-)$. Let
\[
 a=e^{-h^2},\quad \bar A=(A_++A_-)/2,\quad
 b=(B_++B_-)/2,\quad z=(B_+-B_-)/2 .
\]
Then $A=a\bar A$ and $B=ab$. In the latter formula the empty path
in each remaining forest accounts for the possibility of reaching the
threshold already at the root. For $d>0$ one has $(d\mp h)_+^2\ge d^2\mp2dh$. Averaging the
two induction hypotheses therefore gives
\[
 d^2[U(b)+z^2]-4dh(1+b)z\le16(1-\bar A).
\]
Here we used
$(U(b+z)+U(b-z))/2=U(b)+z^2$ and
$U(b+z)-U(b-z)=4(1+b)z$. Completing the square and using $b\le1$ gives
\[
 d^2 U(b)\le16(1-\bar A)+4h^2(1+b)^2
            \le16(1-\bar A)+16h^2.
\]
Multiply by $a$ and use $U(ab)\le aU(b)$ and $ah^2\le1-a$ to obtain \eqref{eq:bellman}.

Finally, scale all increments by $(\eps d)^{-1}$ and use threshold $1/\eps$. On the event
in \eqref{eq:small} the scaled energy is at most one. Since $U(B)\ge 2B$, the one-sided
probability is at most $8e\,\eps^2$. Applying this also to the negative increments gives
the result.
\end{proof}

\begin{prop}[Simultaneous forest maxima]\label{prop:forest-vector}
Consider any finite family indexed by $j$ of forests compatible with the same linear order
on $X$. The functions $h_{j,v}$ may differ between forests. For $0<q\le2$ we have
\begin{equation}\label{eq:vector-tree}
  \Big\|\Big(\sum_j M_j^2\Big)^{1/2}\Big\|_q
  \le C_q\Big\|\Big(\sum_j T_j\Big)^{1/2}\Big\|_q .
\end{equation}
\end{prop}

\begin{proof}
Let $\F_t$ be the common filtration revealing the first $t$ coordinates in the original
linear order. First consider a positive weight $w$ satisfying
\begin{equation}\label{eq:weight}
                w\le B\,\E(w\mid\F_t)\quad\text{for all }t.
\end{equation}
Write $\nu=w\,\dd\PP$. We show for a single forest that
\begin{equation}\label{eq:weighted-tree}
                 \E wM^2\le C_B \E wT .
\end{equation}
Let $\tau$ be the first time $|Z_v|>\lambda>0$ in the common order.
For each $t$, take the atoms of $\F_t$ contained in $\{\tau=t\}$.
Each such atom fixes the entire prefix through that vertex. If the
atom meets $\{T\le\delta^2\lambda^2\}$, $0<\delta<1$, then all path values seen so far are
bounded in modulus by $(1+\delta)\lambda$. Indeed the possible overshoot is at most the
magnitude of the last increment.

The remaining vertices, with the inherited edges, form a forest. The unfrozen signs are
independent, and each new coefficient is a function only of strict ancestors in this
forest, with the frozen bits fixed. Each remaining path starts at zero or at one of the
path values already seen. A later hit above $3\lambda$ in modulus requires a remaining path
sum of modulus greater than $\lambda$. Thus on any first-hit atom, the conditional
probability of $\{M>3\lambda,T\le\delta^2\lambda^2\}$ is at most $16e\delta^2$ by
Lemma~\ref{lem:tree-small}. We condition on the first crossing in the common order, without
selecting a future successful path.

By \eqref{eq:weight} on each such atom,
\[
 \nu\{M>3\lambda\}
 \le\nu\{T>\delta^2\lambda^2\}+16eB\delta^2\,\nu\{M>\lambda\}.
\]
Integration against $2\lambda\,\dd\lambda$ gives
$\E wM^2/9\le\delta^{-2}\E wT+16eB\delta^2\E wM^2$.
Choose $\delta$ sufficiently small in terms of $B$ to prove \eqref{eq:weighted-tree}. This
already gives \eqref{eq:vector-tree} at $q=2$ by taking $w=1$.

For $0<q<2$ write $R=(\sum_jT_j)^{1/2}$ and $V=(\sum_j M_j^2)^{1/2}$. Fix $\eta>0$, let
$W=R^{q/2}+\eta$ and set
\[
 L_t=\max_{s\le t}\E(W\mid\F_s),\qquad
 L=L_{\abs X},\qquad r=2(2-q)/q,\qquad w=L^{-r}.
\]
On an atom of $\F_t$, the initial mean of the remaining nonnegative
martingale is at most $L_t$. Applying the first-crossing estimate
on that atom gives
\[
 \PP(L>2L_t\mid\F_t)\le \tfrac12,\qquad
 \E(w\mid\F_t)\ge \tfrac12(2L_t)^{-r}.
\]
Hence $w\le L_t^{-r}\le 2^{r+1}\E(w\mid\F_t)$.
This is a single weight for the entire family. Sum \eqref{eq:weighted-tree} over $j$ and
use $L\ge W$, followed by Doob's inequality, to obtain
\begin{align*}
 \E V^q
 &\le(\E wV^2)^{q/2}\big(\E w^{-q/(2-q)}\big)^{1-q/2}\\
 &\le(C_B\E wR^2)^{q/2}(\E L^2)^{1-q/2}
 \le (C_B\E R^q)^{q/2}(4\E W^2)^{1-q/2}.
\end{align*}
Indeed $wR^2\le R^q$ and $rq/(2-q)=2$. Letting $\eta\downarrow0$
proves the estimate.
\end{proof}

\section{Doubling the exponent}\label{sec:doubling}

Let $\U(p)$ denote the uniform boundedness on $L_p(\ell_2)$ of the predictable column
transforms in Section~\ref{sec:orders}. Uniformity is over the finite set, the distance,
the list of centers and all choices of multipliers. Each transform is self-adjoint in the
integral pairing, since it is diagonal in its orthogonal Haar system. Thus $\U(p)$ implies
$\U(p')$, where $p'=p/(p-1)$. Orthogonality gives $\U(2)$. We use $\U(q)$ at the current
exponent
to control both the sum of squares and the maxima in individual
columns. This avoids invoking any vector maximal inequality for
unrelated filtrations.

\begin{lemma}\label{lem:davis}
Suppose $1<q<\infty$ and $\U(q)$ holds. With $F,S$ as in \eqref{eq:FS}, let $f_i^*$ denote
the maximum of the absolute values of the successive conditional means of $f_i$ in its own
order. Then
\[
  \norm S_q+\Big\|\Big(\sum_i(f_i^*)^2\Big)^{1/2}\Big\|_q
            \le C_q\norm F_q.
\]
\end{lemma}

\begin{proof}
Apply independent random signs to the means and the differences of the $f_i$ and write $Y$
for the resulting pointwise Euclidean length. Then $\E_\eps Y^2=S^2$ and $\E_\eps
Y^4\le3S^4$ by the scalar fourth moment of Rademacher sums and Cauchy--Schwarz. At points
with $S>0$, Cauchy--Schwarz on the event $\{Y^2\ge S^2/2\}$ gives probability at least
$1/12$ for that event. Hence $S^q\lesssim_q\E_\eps Y^q$. Integrate and use $\U(q)$.

For the maximal assertion we give the pathwise argument, in the spirit of Beiglb\"ock and
Siorpaes \cite{BS}. For any real path $x_0,\ldots,x_N$, put $d_j=x_j-x_{j-1}$ and
\[
 Q_t=(x_0^2+\textstyle\sum_{j=1}^t d_j^2)^{1/2},\qquad
 A_t=\max\{Q_t,\max_{j\le t}|x_j|\},\qquad V_t=A_t+x_t^2/A_t,
\]
with $0/0=0$. Then
\begin{equation}\label{eq:davis}
 \max_{t\le N}|x_t|\le15Q_N+2\sum_{t=1}^N \frac{x_{t-1}}{A_{t-1}}d_t .
\end{equation}
Indeed write $a=A_{t-1}$, $b=A_t$, $x=x_{t-1}$, $d=d_t$. For $a>0$ and $|d|\le a$,
\[
  V_t-V_{t-1}-2xd/a
     =(b-a)\left(1-\frac{(x+d)^2}{ab}\right)+d^2/a.
\]
The first summand is nonpositive if $b=|x+d|$, vanishes if $b=a$, and is at most
$Q_t-Q_{t-1}$ if $b=Q_t$. The second is at most $(1+\sqrt2)(Q_t-Q_{t-1})$. For $|d|>a$ the
left side is at most $2b+2|d|\le6|d|\le6(1+\sqrt2)(Q_t-Q_{t-1})$, also when $a=0$. The zero
step at $a=0$ is trivial. Sum and use $V_0=2Q_0$ and $V_N\ge A_N$.

For the estimates above, use
$Q_t-Q_{t-1}=d^2/(Q_t+Q_{t-1})$ for $d\ne0$. In the small step case
the denominator is at most $(1+\sqrt2)a$ and in the large step case
it is at most $(1+\sqrt2)|d|$. In the latter case also $b\le2|d|$. Both step constants are
bounded by $15$.

Apply \eqref{eq:davis} in the separate orders. The coefficient of $d_t$ inside the sum is
predictable and has modulus at most one. If $h_i$ is the transform with these coefficients
and zero mean,
then $f_i^*\le15S_{b_i}(f_i)+2|h_i|$, where $S_{b_i}(f_i)$ is the
single component square function from \eqref{eq:FS}. Take the Euclidean
norm over $i$ and then the $L_q$ norm. The square estimate just proved
and $\U(q)$ applied to that transform give the conclusion.
\end{proof}

\begin{prop}\label{prop:doubling}
For $1<q\le2$, $\U(q)$ implies
\begin{equation}\label{eq:common-q}
          \norm{\Dstar g}_q\le C_q\norm g_q .
\end{equation}
Consequently $\U(s)$ implies $\U(2s)$ whenever $2\le s<\infty$.
\end{prop}

\begin{proof}
Strip off the outer sign by putting $z_c=r_cD_cg$. This function depends only on
coordinates below $c$. The single original order in Lemma~\ref{lem:davis} gives
\begin{equation}\label{eq:zsq}
          \Big\|\Big(\sum_c z_c^2\Big)^{1/2}\Big\|_q
             \le C_q\norm g_q .
\end{equation}
For $b>a$, the diagonal term \eqref{eq:U} becomes
$r_a E_{F^-_{\rho(a,b)}(a)}z_a$. Its modulus is bounded by the maximum of the conditional
means of $z_a$ in column $a$, and this maximum also covers $b\le a$. Lemma~\ref{lem:davis}
applied to the list $(z_a)$ and \eqref{eq:zsq} give the required bound for the diagonal
terms.

Only positive distances occurring in the cube are needed.
For each $(a,n)$ use the forest whose paths are $F_{n-1}(c)$. At vertex $c$ use the
increment $r_a g_{c,a}$ if $c>a$ and $\rho(a,c)=n$, and zero otherwise. As seen in
\eqref{eq:H}, this is $r_c$ times a function of the strict ancestors of $c$.
Equation~\eqref{eq:V} sums these increments on a strict path, up to
the sign $r_a$. Indeed the increment at $c$ requires the sign $r_c$
and all its remaining bits belong to the same path through $c$.
The strict path at $b$ ends at its parent or is empty. Each pair $a<c$
is charged just once in the energy, at $n=\rho(a,c)$. The maximum over radii for fixed $a$
is bounded by the Euclidean norm of the path maxima over these radii.
Proposition~\ref{prop:forest-vector} thus gives
\[
 \Big\|\Big(\sum_a\max_b |V_{a,b}|^2\Big)^{1/2}\Big\|_q
 \le C_q\Big\|\Big(\sum_c\sum_{a<c}|g_{c,a}|^2\Big)^{1/2}\Big\|_q .
\]
Here the exact block identity for $a<c$ is
\begin{equation}\label{eq:block}
                     g_{c,a}=r_cD_{a,c}z_c .
\end{equation}
Indeed $D_c$ retains precisely the frequencies with original maximum
$c$. After removing $c$, the last remaining bit in order $c$ is the
farthest predecessor. A singleton leaves a constant and is annihilated
by $D_{a,c}$. By the square estimate of Lemma~\ref{lem:davis} applied to $(z_c)$, followed
by \eqref{eq:zsq}, the right side is bounded by a constant times $\norm g_q$. This proves
\eqref{eq:common-q}.

Given $\U(s)$ with $s\ge2$, duality gives $\U(q)$ at
$q=s'=s/(s-1)\in(1,2]$. Thus $q=p/(p-2)$ when $p=2s$. Apply Lemma~\ref{lem:terminal} with
$p=2s$ and \eqref{eq:common-q}. The equivalence between $F$ and $S$ at $p$ implies $\U(p)$,
since the transforms decrease $S$ pointwise.
\end{proof}

\begin{lemma}[Interpolation]\label{lem:interp}
The assertion $\U(p)$ holds for every $1<p<\infty$.
\end{lemma}
\begin{proof}
Starting with $\U(2)$ and iterating Proposition~\ref{prop:doubling}
gives all $2^k$, $k\ge1$. Duality gives their conjugates.
We record the interpolation step for both scalar and vector operators.
Let $T$ be linear with bounds $C_r,C_s$ in $L_r$ and $L_s$ for
$r<p<s$, using the Euclidean norm $|\cdot|$ in the vector case.
At level $\lambda>0$ split $f$ according to $|f|>\lambda$ or
$|f|\le\lambda$. The triangle inequality and Chebyshev's inequality give
\begin{align*}
 \PP(|Tf|>2\lambda)
 &\le C_r^r\lambda^{-r}\E[|f|^r\one_{\{|f|>\lambda\}}]\\
 &\quad+C_s^s\lambda^{-s}\E[|f|^s\one_{\{|f|\le\lambda\}}].
\end{align*}
Integrating against $p2^p\lambda^{p-1}\dd\lambda$ and reversing the
order of integration gives
\[
 \|Tf\|_p^p\le p2^p
 \left(\frac{C_r^r}{p-r}+\frac{C_s^s}{s-p}\right)\|f\|_p^p .
\]
The bounds are uniform since the transform is fixed before the split
and the endpoint bounds are uniform for all transforms.
\end{proof}

\section{The unconditional basis}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{th:main}]
\emph{Uniform bounds on finite cubes.} First work on $X$. Iteration from $2$ gives the
comparisons \eqref{eq:compare} at $p=4,8,16,\ldots$. By \eqref{eq:outer} they bound all
sign operators in \eqref{eq:basis}, uniformly in $X,\rho$ and the signs. At $p=4$ one can
use \eqref{eq:K4} directly.

On the finite cube the indicated functions form a complete orthogonal system. Within a
column the common sign cancels in the product. At one
Haar level the supports are disjoint. At different levels the last
sign is independent of the remaining factors and has mean zero. Across columns the largest
coordinate in the product occurs once and has mean zero. Every nonconstant Walsh character
belongs to the span by extracting its largest coordinate and expanding the rest in that
column's Haar system. Therefore each real sign operator acts on the entire finite function
space. For real inputs one has uniform bounds at the conjugate exponents
as well, since the sign operator is diagonal on the orthogonal basis
and hence is its own adjoint under the integral pairing. The scalar
case of the calculation in Lemma~\ref{lem:interp} gives bounds for
the intermediate exponents, again with no dependence on the cube.
For $f=u+\mathrm i v$ and a real sign operator $T$ the complexification
satisfies
\[
 \|Tu+\mathrm i Tv\|_p\le \|T\|_{\mathbb R}(\|u\|_p+\|v\|_p)
       \le 2\|T\|_{\mathbb R}\|f\|_p .
\]
Thus real signs act boundedly on complex inputs for all $1<p<\infty$.
This suffices for convergence over finite subsets. If desired, real
coefficient contractions are convex combinations of signs on a finite
cube. Splitting each complex multiplier of modulus at most one into
its real and imaginary parts then costs at most one further factor
of two.

\emph{Passing to the product.} Take now $I=\omega_1$. For a finite linear combination of
\eqref{eq:basis}, put in $X$ every coordinate appearing in a label, including the entire
past $P(a,b)$ for each selected atom. Add one coordinate if $X$ is empty. Restriction of
$\rho$ to $X$ preserves all these pasts. Thus every selected vector belongs to the finite
orthogonal system on $X$. Assign arbitrary signs to the unselected members of that system.
Norms of the given sums and their sign changes agree with their finite-cube norms. This
yields the same uniform bound on the algebraic span.

Orthogonality also passes to this span by taking the union of the
coordinates in any two labels. There is no need for a finite set
closed under the past operation at every pair of its members.

The Walsh span is contained in the algebraic span of \eqref{eq:basis}. Indeed, after
extracting the largest coordinate from a finite character, a finite initial segment of its
column contains all remaining coordinates. Its finite Haar expansion suffices. The algebra
of finite cylinders generates the product $\sigma$-algebra. The sets approximable in measure
by this algebra form a $\sigma$-algebra. Indeed they are closed under
complements and finite unions, and a countable union is approximated
by finite partial unions by continuity from below. For indicators,
the $p$th power of the error is the measure of the symmetric difference.
Approximation by simple functions proves density.

\emph{Convergence and uniqueness.} For $h\in\Br$ put
$\phi_h(f)=\int f h\,\dd\PP/\int h^2\,\dd\PP$.
These are continuous functionals by H\"older's inequality, since each
$h$ is bounded. They are biorthogonal to the indicated family.
For a finite $J\subseteq\Br$ put $P_J f=\sum_{h\in J}\phi_h(f)h$.
On the algebraic span $P_J$ is half the sum of the identity and the
sign operator which is positive on $J$ and negative elsewhere.
By density, $C=\sup_J\|P_J\|<\infty$.
Given $f$ and $\eps>0$ take a polynomial $u$ with
$\|f-u\|_p<\eps/(1+C)$. Every $J$ containing its finite set of
labels then satisfies
\[
   \|P_J f-f\|_p\le (1+C)\|f-u\|_p<\eps .
\]
This is convergence of the full net. Application of $\phi_h$ to any
convergent expansion of $f$ determines its coefficient at $h$.
Moreover only finitely many summands can have norm exceeding $1/m$
for each positive integer $m$, by the Cauchy criterion applied to
two finite sets differing in a single new label. The support is
therefore countable. The coefficients in \eqref{eq:expansion} agree
on intersections of the spaces for different $p$.

\emph{Density and atoms.} The space is nonseparable since distinct coordinate signs have
mutual $L_p$ distance $2^{1-1/p}$. The density character is exactly $\aleph_1$ by counting
the finite cylinder functions with rational real and imaginary parts. The measure is
atomless, since an atom of positive measure would lie modulo null sets in one cell of every
finite coordinate partition. Its measure would be at most $2^{-m}$ for each $m$.
\end{proof}

\begin{prop}[Regular Borel Haar measure]\label{prop:borel}
For any set $I$ the identity on finite cylinder functions induces a
surjective linear isometry from the product $L_p(\Omega_I)$ onto the
$L_p$ space for regular Borel Haar probability on the compact group
$\Omega_I$, $1\le p<\infty$. Hence Theorem~\ref{th:main} holds in
the convention of \cite[Section~3.3]{Pop}.
\end{prop}
\begin{proof}
Every cylinder on $m$ prescribed coordinates specifying one assignment
is a coset of a subgroup of index $2^m$. It therefore has Haar measure
$2^{-m}$. Uniqueness of probability measures on a generating algebra
gives agreement on the product $\sigma$-algebra, which is contained
in the Borel $\sigma$-algebra. Thus the inclusion of measurable functions
induces an isometry on equivalence classes. For a Borel set $E$ and
$\delta>0$, regularity supplies a compact $K\subset E$ and an open
$O\supset E$ with Haar measure of $O\setminus K$ less than $\delta$.
A finite collection of basic clopen cylinders contained in $O$ covers
$K$. Its union approximates $E$ in measure. The isometry has dense
range by indicator approximation and closed range by completeness.
This proves surjectivity without identifying the two $\sigma$-algebras
as sets. Completion of either measure gives the same $L_p$ up to the
canonical isometry, since each completed measurable set agrees with
an original measurable set modulo a null set.
\end{proof}

\section{Several inputs and repeated centers}\label{sec:many}

The basis argument needed a single test function $g$ in the
terminal-value identity. We now prove the stronger assertion
\eqref{eq:strongcommon}. Its extra feature is that different inputs
can use different maximizing centers at the same coordinate and point.

\begin{prop}\label{prop:forest-high}
Proposition~\ref{prop:forest-vector} holds also for $2<q<\infty$.
\end{prop}
\begin{proof}
Put $\alpha=q/2$, $\beta=\alpha/(\alpha-1)$ and fix $1<s<\beta$. For $w\ge0$ write
$\nu_w=w\,\dd\PP$ and
\[
       W=\Big(\max_t\E(w^s\mid\F_t)\Big)^{1/s},\qquad
       D=\Big(\frac{\beta}{\beta-s}\Big)^{1/s}.
\]
By Doob's inequality $\norm W_\beta\le D\norm w_\beta$. On each first-hit atom $H\in\F_t$ in $\{\tau=t\}$ as in
Proposition~\ref{prop:forest-vector}, the conditional
probability of the event $E=\{M>3\lambda,T\le\delta^2\lambda^2\}$ is at most $16e\delta^2$.
Applying H\"older's inequality on $H$ gives
\[
     \nu_w(E\cap H)\le
       (16e\delta^2)^{1-1/s}\PP(H)
       \Big(\frac{1}{\PP(H)}\int_H w^s\,\dd\PP\Big)^{1/s}
     \le (16e\delta^2)^{1-1/s}\nu_W(H).
\]
The atoms partition $\{M>\lambda\}$. Adding the event
$\{T>\delta^2\lambda^2\}$ gives
\[
 \nu_w(M>3\lambda)\le\nu_w(T>\delta^2\lambda^2)
       +(16e\delta^2)^{1-1/s}\nu_W(M>\lambda).
\]
Integrate against $2\lambda\,\dd\lambda$. All the forests use the same $W$. With $A=\sum_j
M_j^2$ and $Q=\sum_j T_j$, summation gives
\[
    \tfrac19 \E wA
       \le\delta^{-2}\E wQ+(16e\delta^2)^{1-1/s}\E WA .
\]
Taking the supremum over weights of $L_\beta$ norm one and choosing $0<\delta<1$ with
$D(16e\delta^2)^{1-1/s}\le1/18$ gives
$\norm A_\alpha\le18\delta^{-2}\norm Q_\alpha$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:difference}]
By Lemmas~\ref{lem:interp} and~\ref{lem:davis} the square and column
maximum bounds hold at $q$. Denote their constants by $K_S,K_M$
respectively and the constant in \eqref{eq:vector-tree} by $K_T$.
First take real inputs and subtract their means. The differences are
unchanged. Write
\[
 G=\Big\|\Big(\sum_i|g_i|^2\Big)^{1/2}\Big\|_q,\qquad
 z_{i,c}=r_cD_cg_i,\qquad
 Z=\Big\|\Big(\sum_{i,c}|z_{i,c}|^2\Big)^{1/2}\Big\|_q .
\]
Use the original order once per input in the square bound to obtain
$Z\le K_S G$. For the diagonal part in \eqref{eq:U} use column $c$
once per pair $(i,c)$ in the maximal bound. This costs $K_M Z$.

For the remaining terms use the forests of Proposition~\ref{prop:doubling},
indexed now by $(i,a,n)$, with paths $F_{n-1}(c)$ for attained positive
distances $n$. By \eqref{eq:block} their increments at $c$ are
$r_c(r_aD_{a,c}z_{i,c})$ when $a<c$ and $\rho(a,c)=n$, and zero
otherwise. The expression in parentheses depends only on strict
ancestors. Writing $S_c$ for the one-column square function, we obtain
\[
 \sum_{i,a,n}\ \sum_{\substack{c>a\\\rho(a,c)=n}}
 |D_{a,c}z_{i,c}|^2 \le \sum_{i,c} S_c(z_{i,c})^2 .
\]
The strict paths in \eqref{eq:V} are bounded by the corresponding
forest maxima. The maximum over radii at fixed $(i,a)$ is bounded by
the Euclidean norm over radii. Thus the off-diagonal part costs at most
$K_T K_S Z$. The triangle inequality gives $B_q=K_S(K_M+K_T K_S)$.

Apply the real bound to the joint list of real and imaginary parts.
For each $i,a$ the maximum of the sum of their two squared differences
is bounded by the sum of their maxima. The input square sum is unchanged,
so the same $B_q$ works. For $q=2$ one may instead sum the squared
estimate of Proposition~\ref{prop:common}, or the stronger
Proposition~\ref{prop:main}, over these real components.
\end{proof}

\subsection*{Eliminating repetitions}
The proof above allowed arbitrary lists from the start. The following
transfer shows why estimates stated with one function per center also
suffice. Primes refer to a larger cube with its own admissible distance.

\begin{lemma}\label{rep}
Given an arbitrary list $c_1,\ldots,c_N$ in $X$, there exist a finite linearly ordered set
$Y$ with an admissible distance $\sigma$, an increasing injection $e:X\to Y$, distinct
centers $k_1,\ldots,k_N$ and a positive integer $B$ such that
\[
 e^{-1}P'(e(a),k_j)=P(a,c_j),\qquad
 e^{-1}(F')^-_{B(n+1)}(k_j)=F_n^-(c_j)
\]
for every $j,a$ and every integer $n\ge0$.
\end{lemma}

\begin{proof}
Use $Y=X\times\{1,\ldots,N+1\}$ in lexicographic order. Put $e(a)=(a,N+1)$ and
$k_j=(c_j,j)$. Let $\pi$ be the first projection, let $r(u)$ be the position of $u$ in $Y$
starting at $1$, and put $B=|Y|+1$. Set
\[
 \sigma(u,v)=B\rho(\pi u,\pi v)+r(u),\qquad u<v .
\]
The remainder determines $u$, ensuring injectivity. For $u<v<w$ the weakly ordered triple
$\pi u,\pi v,\pi w$ still satisfies \eqref{eq:rho}, by the zero convention. Multiply by
$B$, add $r(u)$ to both sides, and increase the offset of the term involving $(v,w)$ to
$r(v)$. This proves both inequalities for $\sigma$.

We have $e(x)<k_j$ precisely for $x<c_j$. These original predecessors occur in their old
order because their integer distances are distinct and all offsets lie strictly between $0$
and $B$. The other original coordinates follow in natural order. In particular the genuine
coordinate for the center is never seen early, even at a column of another copy in the same
block. This gives the first identity. The second follows from $Bd+r\le B(n+1)$ if and only
if $d\le n$, for integer $d$ and $0<r<B$.
\end{proof}

Consider $a<c<b$ with $(\rho(a,c),\rho(a,b),\rho(c,b))=(2,1,2)$. These data satisfy both
inequalities. Replacing $r(u)$ by the position just within its own block would fail. Take
the second copy of $a$ and the first copies of $c,b$. The second inequality would require
$2B+2\le\max(B+2,2B+1)$. Global ranks are increasing even across block boundaries.

For real functions define
\[
 S_b(f)^2=|\E f|^2+\sum_a|D_{a,b}f|^2,\qquad
 M_b(f)=\max_n|E_{F_n^-(b)}f|.
\]
Fix $1<q<\infty$. Consider three estimates separately. For $T_b=S_b$ or $M_b$, assume
\begin{equation}\label{op}
 \Big\|\Big(\sum_j |T_{c_j}(f_j)|^2\Big)^{1/2}\Big\|_q
 \le K\Big\|\Big(\sum_j |f_j|^2\Big)^{1/2}\Big\|_q
\end{equation}
for distinct $c_j$ on all admissible finite cubes. In the third case assume \eqref{op} for distinct centers with $T_{c_j}(f_j)=h_j$ for all
outputs satisfying $|\E h_j|\le|\E f_j|$ and $|D_{a,c_j}h_j|\le|D_{a,c_j}f_j|$ at
every coordinate and point.

\begin{prop}\label{prop:lift}
In each case \eqref{op} holds for arbitrary lists with the same $K$.
\end{prop}
\begin{proof}
For any $f$ let $Lf(y)=f(y\circ e)$. This lift preserves distributions and, for $A\subseteq
Y$, satisfies $E_A L=L E_{e^{-1}A}$ by independence. Put $Lf_j$ in column $k_j$ and zero in
the remaining columns. Lemma~\ref{rep} gives
\[
 D'_{e(a),k_j}Lf_j=L D_{a,c_j}f_j,\qquad
 D'_{u,k_j}Lf_j=0\quad(u\notin e(X)).
\]
Hence the square function lifts exactly, and the domination conditions are preserved for
the outputs $Lh_j$. The inverse images of the successive prefixes of the larger order
give all original prefixes, with possible repetitions. This holds
both before the center and along the entire order. Thus $M_b$ and
the full column maximum in Lemma~\ref{lem:davis} each commute with
the lift. These two maxima can differ on general functions, but agree
on $z_{i,c}$ in column $c$. Apply \eqref{op} on $Y$.
\end{proof}

\section{Consequences for finite measures}\label{sec:applications}

We record the precise relation between the embedding and basis
questions. The only structural input in this section is the classical
Maharam decomposition of a finite measure algebra.

\begin{cor}\label{cor:maharam}
Fix $1<p<\infty$ and a scalar field. Every finite-measure $L_p$ of
density at most $\aleph_1$ has an unconditional basis. Moreover the
following existence statements are equivalent.
\begin{enumerate}
\item Some nonseparable finite-measure $L_p$ embeds isomorphically
in a space with an unconditional basis.
\item $L_p(\Omega_{\omega_1})$ embeds isomorphically in such a space.
\end{enumerate}
\end{cor}
\begin{proof}
By Maharam's theorem \cite[332B--332C]{Fremlin}, see also
\cite[Section~3.3]{Pop}, a finite measure algebra splits, modulo null
sets, into at most countably many positive atoms and homogeneous
atomless pieces. After normalization each of the latter is the measure
algebra of a fair product $\Omega_\kappa$ for an infinite cardinal
$\kappa$. The countability follows from finiteness of the total mass.
On simple functions a measure-algebra isomorphism transports indicators
and preserves the norm for normalized measures, hence extends by density.
Multiplying on each normalized piece by the $p$th root of its original
mass absorbs its weight. Thus the space is linearly isometric to the
$\ell_p$-sum of scalar blocks and the corresponding probability $L_p$
spaces. This argument works over either field.

An infinite block has density $\kappa$ by the separated signs and the
rational cylinders. Under the density bound its type is therefore
$\aleph_0$ or $\aleph_1$. The countable cube uses the restriction of
\eqref{eq:basis} to the first $\omega$ coordinates. All pasts there
are unchanged, and the finite Walsh span is dense. Thus there is a common
bound on the finite projections of all blocks, including the scalar
blocks. Their union gives the required basis, since its finite projections
act blockwise with that bound, its span is dense, and uniqueness holds in
each block. The zero space has the empty basis.

For the equivalence, a nonseparable space in (1) must have a block
of uncountable type, since a countable sum of separable spaces is
separable. Choosing $\aleph_1$ coordinates in that block embeds the
first uncountable cube space isometrically. Composing with the embedding
in (1) gives (2). The converse follows by taking the cube itself.
\end{proof}

\begin{cor}\label{cor:popov}
For $1<p<\infty$ the space $L_p([0,1]^2)$ admits an unconditional basis with a subfamily
whose closed span is the space of functions of the first variable and whose unconditional
constant equals that of the whole basis.
\end{cor}
\begin{proof}
This is the implication in \cite[Theorem 8]{Pop} applied to our basis. See also \cite{Tak}
for a different approach to this separable question. Fix $p$ and the scalar field. We use
the supremum of the norms of sign operators with signs in $\{-1,1\}$ as unconditional
constant. By density it is enough to test finite sums. Choose a sequence of such tests
approaching the optimal constant of \eqref{eq:basis}. The union of their coordinate
supports is countable, so choose a countably infinite initial segment $I$ of $\omega_1$
containing them. Enlarge it to a countable initial segment $J$ with $J\setminus I$
infinite. The bases obtained by restriction to $I$ and $J$ are subfamilies of the original
one, since the past of each label is unchanged. Each has dense span in the appropriate
coordinate space by the
Walsh expansion. Both inherit the upper bound and include every
chosen test, so their constants equal the original one. The ordinary binary expansion model
identifies the two blocks of coordinates $I$ and $J\setminus I$ with the two Lebesgue
variables, up to null sets. Indeed each binary interval of length $2^{-n}$
has a preimage of measure $2^{-n}$, and outside the dyadic ambiguity
binary expansion is invertible. Under this identification the subfamily
on $I$ spans precisely the first-variable functions. The remaining
labels include all signs indexed by $J\setminus I$.
\end{proof}

\appendix
\section{A construction of the ordinal distance}\label{sec:construction}

Existence on $\omega_1$ is classical \cite{Tod,HRST}. We give the
argument to specify all the properties used in the analytic proof.

\begin{prop}\label{prop:ord}
Every well-ordered set with countable proper initial segments admits
an admissible distance. In particular this holds on $\omega_1$ in ZFC.
\end{prop}
\begin{proof}
For each nonempty predecessor set fix a surjection onto it from
$\N$. All choices below can be made using these enumerations, the
given well-order and the usual order on the integers. No restriction
on the cardinality of the continuum is used.

Construct each column $G_b(x)=\rho(x,b)$ for $x<b$ by well-founded recursion. Along with
positivity, injectivity and \eqref{eq:rho} maintain the following gap property for each
column.
\begin{equation}\label{eq:gap}
 \forall k,t\in\N\quad \exists L\in\N,\ L\ge t\quad
   \forall x<b\quad G_b(x)\notin (L,k(L+1)].
\end{equation}
Here $\N$ includes zero. The column with no predecessors is empty. Fix a nonempty
predecessor set for $b$ and suppose all earlier columns have been constructed. For an old
center $v<b$ let
$B(v,L)=\{v\}\cup\{x<v:G_v(x)\le L\}$.
Any two points of this ball are at distance at most $L$ by \eqref{eq:coherence}, and it
contains at most $L+1$ points.

A stage consists of a ball $B(u,T)$ and distinct labels $f(x)\in[1,T]\cap\N$ on it such
that for all $x<y$ in the ball,
\begin{equation}\label{eq:stage}
 f(x)\le\max\{G_y(x),f(y)\},\qquad
 G_y(x)\le\max\{f(x),f(y)\}.
\end{equation}
For an initial stage take any $u<b$. Use \eqref{eq:gap} at $u$ with $k=2$, choose the
resulting $L$, and set $T=2(L+1)$. The balls at radii $T$ and $L$ agree. Label their points
in increasing order using consecutive integers beginning at $L+1$. These labels satisfy
\eqref{eq:stage}.

Given a stage, a requested predecessor $w<b$ and $k\in\N$, take $v=\max(u,w)$ and choose
$L\ge\max(k,T)$ so that $u\in B(v,L)$ and
\[
             N=(k+2)(L+1),\qquad B(v,N)=B(v,L).
\]
This uses \eqref{eq:gap} at $v$ with factor $k+2$, requesting also $L\ge G_v(u)$ when $u<v$. The segment
through $u$ of this larger ball is $B(u,L)$. Keep all old labels. Label each newly included
point $x$ of this segment by $G_u(x)$, which lies in $(T,L]$.

To check \eqref{eq:stage} on this segment, pairs of new points use the old column at $u$.
If $x$ is old and $y$ new, then $G_u(x)\le T<G_u(y)$, so $G_y(x)\le G_u(y)$. If $x$ is new
and $y$ old, then $G_y(x)=G_u(x)$, directly for $y=u$ and by \eqref{eq:exact} otherwise.
These checks also show that all new labels on the segment are compatible with the old ones.

Label the points of the larger ball strictly above $u$ in increasing order, starting at
$(k+1)(L+1)$. They receive distinct labels no greater than $N$, exceeding $L$. Whenever the
second point of a pair is in this last segment its label is larger than the first label and
the distance between the points. This verifies \eqref{eq:stage} and completes a stage on
$B(v,N)$. No label lies in $(L,k(L+1)]$, and every new label exceeds the previous cutoff $T$.

List the predecessors of $b$ by a surjection from $\N$, permitting repetitions. In step $j$
request the $j$th predecessor and use $k=j$. The stages increase by inclusion and the
cutoffs tend to infinity. Every $x<b$ is eventually below or equal to a stage center $u$.
At any later stage of cutoff $N$ the center $u$ is still present, so the later stage
contains $B(u,N)$ by \eqref{eq:coherence}. Hence $x$ eventually appears. The union of the
labels gives $G_b$ satisfying \eqref{eq:stage} for every pair, and the requested gaps
persist since later labels exceed the earlier cutoff. Taking $j\ge\max(k,t)$ proves
\eqref{eq:gap}. This completes the recursion.
\end{proof}

\section{A two-chain estimate at exponent two}\label{sec:chains}

Here we give a second bound for the common difference square
function on a finite ordered cube. We fix the revealed coordinate and order all the columns
at once. The resulting two
chains depend on that coordinate. All functions in this appendix are real.

\subsection*{Intervals of columns}
In column $b$ reveal $x<b$ by increasing $\rho(x,b)$, then reveal $x\ge b$ in the original
order. Fix $a$. Let $P_b$ be the coordinates before $a$, $Q_b=P_b\cup\{a\}$ and
$D_{a,b}=E_{Q_b}-E_{P_b}$. Write $Q_*=\{x:x\le a\}$. If $b\le a$ then $Q_b=Q_*$. Otherwise
set $n_b=\rho(a,b)$. By \eqref{eq:rho} and injectivity,
\begin{equation}\label{eq:visible}
 Q_b=\{a\}\cup\{x<a:\rho(x,a)\le n_b\}
        \cup\{a<x<b:\rho(x,b)<n_b\}.
\end{equation}
Indeed for $x<a<b$, the condition $\rho(x,a)\le n_b$ gives $\rho(x,b)\le n_b$, strictly by
injectivity. The converse is the second inequality in \eqref{eq:rho}. In the last set of
\eqref{eq:visible} one has $\rho(a,x)=n_b$ by both inequalities.

\begin{lemma}\label{lem:interval}
There is a linear ordering of columns with the $Q_*$ columns from $b\le a$ at the end, such
that for each $x$ the columns with $x\in Q_b$ form an interval.
\end{lemma}
\begin{proof}
Give the columns $b\le a$ a common level larger than all distances. Sort by increasing
level $n_b$, breaking ties lexicographically by the indicator of $P_b$ in the original
order of $X$, with $0<1$. Remaining ties are immaterial. For $x<a$ membership is increasing
with the level, and $a$ is always present. If $x>a$ is in $Q_c$ and $Q_d$, both levels
equal $n=\rho(a,x)$. For $y<x$, we have $\rho(y,c)<n$ exactly when $\rho(y,x)<n$, since
$\rho(x,c)<n$. The same holds for $d$. The two indicators therefore agree up through $x$.
Any intervening column has the same level and the same lexicographic prefix, including the
bit at $x$.
\end{proof}

Let $L_b$ be the union of the $Q$'s through position $b$ in this order, $R_b$ the union
from that position to the end. Both contain $Q_b$. By the interval property a coordinate occurring on both sides occurs at $b$. Hence
\[
             L_b\cap R_b=Q_b,\qquad Q_*\subseteq R_b.
\]
Let $\mathcal E_a$ consist of the $C$ containing $a$ and contained in at least one $Q_c$.
Let $H=\widehat H_a$ be the Walsh projection of a real input $g$ onto these frequencies.
Each such $C$ is contained wholly in $L_b$ or wholly in $R_b$ for every cut $b$, since its
witness $Q_c$ lies on at least one side. This is stronger than $C\subseteq L_b\cup R_b$.
Checking each frequency gives
\begin{equation}\label{eq:cross}
       D_{a,b}g=E_{Q_b}H=E_{L_b}H+E_{R_b}H-H .
\end{equation}

The whole-frequency condition matters. For an arbitrary character
supported on the union but on neither side, the last expression in
\eqref{eq:cross} would contribute its negative, whereas the projection
onto the intersection would be zero.

Put $Z=E_{Q_*}H$, $V=H-Z$, and $G=\E|g-\E g|^2$. Then $Z$ is the original-order martingale
difference at $a$, since
$Q_*$ is itself a witnessing set for all frequencies of maximum $a$.
We have $Z\perp V$ by orthogonal projection. Moreover
\begin{equation}\label{eq:energy}
          \sum_a\E Z_a^2=G,\qquad
          \sum_a\E V_a^2\le G,\qquad
          \sum_a\E \widehat H_a^2\le 2G .
\end{equation}
To see the middle inequality take $C\in\mathcal E_a$ with original maximum $c>a$. Its
witness must have $b>c$ and $\rho(c,b)<n_b$, so $\rho(a,c)=n_b$. Each $y\in
C\setminus\{a,c\}$ satisfies $\rho(y,c)<n_b$ by \eqref{eq:rho}. Thus $a$ is determined by
$C$ as the unique farthest predecessor of $c$ in $C$. Apply Parseval. Here $V_a$ contains
only frequencies actually selected
by some column. We have not replaced it by the sum of all the candidate
blocks $g_{c,a}$ from Section~\ref{sec:four}.

\subsection*{Two terminal values}
For a chain of coordinate sets and a real terminal variable $h$ let $A_\pm$ be the maximum
of $0$, $\pm h$ and all conditional means of $\pm h$ on the chain. First crossing of a
positive threshold $\lambda$ gives
$\lambda\PP(A_+>\lambda)\le\E[h\one_{\{A_+>\lambda\}}]$.
Integrate in $\lambda$ and repeat for $-h$ to get
\begin{equation}\label{eq:doob}
 \E A_\pm^2\le 2\E[(\pm h)A_\pm],\qquad
 \E[(A_+-h)^2+(A_-+h)^2]\le 2\E h^2 .
\end{equation}

\begin{prop}\label{prop:main}
Let $M_a=\max_b|D_{a,b}g|$. Uniformly in $X$ and $\rho$,
\[
      \sum_a\E M_a^2\le \frac{9221}{600}G\le\frac{123}{8}G.
\]
\end{prop}

\begin{proof}
We first indicate why the two chains give a bound of $18G$.
Read the chain $(R_b)$ backwards. In any chain with terminal value $h$,
the squared maximum of the absolute deviations from $h$ is at most
$(A_+-h)^2+(A_-+h)^2$. Its expectation is at most $2\E h^2$
by \eqref{eq:doob}. Since $E_{R_b}Z=Z$, we may write
$D_{a,b}g=E_{L_b}H+E_{R_b}V-V$. Ordinary Doob on the first chain,
the deviation bound on the second, and \eqref{eq:energy} give
\[
 \|\Dstar g\|_2\le
 2\Big(\sum_a\E\widehat H_a^2\Big)^{1/2}
 +\sqrt2\Big(\sum_a\E V_a^2\Big)^{1/2}\le3\sqrt{2G}.
\]
To improve the bound, retain $H$ on the left and use
$W=V+Z/5$ on the right. Since $E_{R_b} Z=Z$, we still have
\begin{equation}\label{eq:shift}
           D_{a,b}g=E_{L_b}H+E_{R_b}W-W.
\end{equation}
Let $A_\pm$ be the left maxima with terminal value $H$ and let $B_\pm$ be the right maxima
with terminal value $W$. Pointwise choose a maximizing column and a sign $\sigma$ giving
$M_a=\sigma D_{a,b}g$. Put
\[
 x=\sigma H,\quad y=\sigma W,\quad u=A_\sigma-x,\quad t=B_\sigma-y.
\]
With $s_\pm=\max(\pm s,0)$, we have $u\ge x_-$, $t\ge y_-$ and $0\le M_a\le u+x+t$. Of the
two squares in \eqref{eq:doob} for $H$, the unselected one is at least $x_+^2$. The
corresponding fact for $W$ and $y_+^2+y_-^2=W^2$ give
\begin{equation}\label{eq:choose}
 \E(u^2+x_+^2)\le 2\E H^2,\qquad
 \E(t^2-y_-^2)\le \E W^2.
\end{equation}
The sign is chosen after applying \eqref{eq:doob} to both fixed signs. No predictability of
this choice is required.

We claim the pointwise estimate
\begin{equation}\label{eq:algebra}
 (u+x+t)^2\le
 \tfrac{11}{4}(u^2+x_+^2)+\tfrac{11}{3}(t^2-y_-^2)+\tfrac{3}{16}(2x-3y)^2 .
\end{equation}
If $y\ge0$, use $u+x+t\le u+x_++t$ and weighted Cauchy--Schwarz with $4/11+4/11+3/11=1$.
Otherwise set $r=-y\in[0,t]$. At fixed $u,x,t$ the right side of \eqref{eq:algebra} is
concave in $r$, since $27/16-11/3<0$. Only $r=t$ remains. There,
\[
  0\le u+x+t\le u+\tfrac13 x_++\tfrac13|2x+3t|,\qquad
  \frac4{11}+\frac4{99}+\frac{16}{27}=\frac{296}{297}<1.
\]
This proves the other endpoint by the same inequality.

By orthogonality, $\E W^2=\E V^2+\E Z^2/25$ and
$\E(2H-3W)^2=\E V^2+49\E Z^2/25$. Thus \eqref{eq:energy}, \eqref{eq:choose} and
\eqref{eq:algebra} yield
\[
 \sum_a \E M_a^2\le
 \left(11+\frac{11}{3}\cdot\frac{26}{25}+\frac3{16}\cdot\frac{74}{25}\right)G
     =\frac{9221}{600}G .
\]
\end{proof}

\subsection*{The real fourth-moment estimate}
By Lemma~\ref{lem:terminal} and Proposition~\ref{prop:main}, the
two inner comparison bounds in \eqref{eq:compare} hold with
$K=\sqrt{123/8}$ at $p=4$. Here $\|g-\E g\|_2\le\|g\|_2$.

For the outer comparison use the following sharper argument. Take a finite martingale on the fair binary
filtration with constant $d_0$, successive differences $d_j$ for $j\ge1$, past values
$u_j$, terminal $Y$ and $T^2=\sum_{j\ge0}d_j^2$. Orthogonality of the differences $u_jd_j$,
then the conditional fourth moment expansion, give
\begin{equation}\label{eq:four}
 \E(Y^2-T^2)^2=4\sum_{j\ge1}\E u_j^2d_j^2
   =\tfrac23\left(\E Y^4-\sum_{j\ge0}\E d_j^4\right).
\end{equation}
Indeed $Y^2-T^2=2\sum_{j\ge1}u_jd_j$. Also the conditional odd
moments of $d_j$ vanish, so the expected increase of the fourth
power at step $j$ is $6\E u_j^2d_j^2+\E d_j^4$. The initial fourth
power is included in \eqref{eq:four}. With $\eta=\sqrt{2/3}$ the reverse triangle
inequality in $L_2$ gives
$(1-\eta)\norm Y_4^2\le\norm T_4^2\le(1+\eta)\norm Y_4^2$.

\begin{cor}\label{cor:bound}
On the first uncountable coin product, the real $L_4$ norm of every coefficient contraction
of the ordinal Haar basis is at most $200$.
\end{cor}
\begin{proof}
The system consists of $1$, $r_b$, and $r_br_a\one_{\{x|_{P(a,b)}=z\}}$ for $a<b$ and each
assignment $z$ of the past of $a$ in column $b$. Every finite polynomial fits into a finite
cube by retaining all the indicated pasts. It has the form $Y=k+\sum_b r_b f_b$ where $f_b$
depends on the predecessors of $b$. Its outer square $T^2=k^2+\sum_b f_b^2$ is $F^2$ for
the inner list including the constant component $k$. Coefficient contractions decrease $S$
pointwise, since at each inner step only one past assignment is active. Consequently the
norm bound is
\[
 \sqrt{\frac{1+\eta}{1-\eta}}\big(K+\sqrt{K^2+1}\big)^2
 =(\sqrt3+\sqrt2)\big(K+\sqrt{K^2+1}\big)^2
 <\frac{3148}{1000}\cdot\frac{127}{2}<200 .
\]
Here the squared factor is at most $4K^2+2$ by the arithmetic--geometric mean inequality.
The first factor is bounded using $\sqrt3<1.733$ and $\sqrt2<1.415$. For any choice of
multipliers $\theta_j\in[-1,1]$ the diagonal map $T_\theta$ on the dense span thus extends
continuously. For the finite basis projections $P_J$ of Section~\ref{sec:conclusion},
$T_\theta P_J Y\to T_\theta Y$ along all finite subsets $J$. This gives the claimed
coefficient action on every vector.
\end{proof}

\clearpage
\section*{Formal verification}
The product-space construction in Theorem~\ref{th:main} is formalized in Lean~4.33.0 with
Mathlib. In the namespace \texttt{ER.Full}, \texttt{omegaOne\_both\_fields}
gives common real representatives and bases over both fields,
\texttt{omegaOne\_exact} gives the density and expansions, and
\texttt{explicit\_witness} records the measure and representative properties.
The declaration \texttt{refutation} negates universal nonembedding over the reals.
The real finite list estimate and the real bounds of Appendix~\ref{sec:chains}
also have formal proofs, sometimes with different intermediate bounds.

The principal declarations were replayed locally with Lean4Lean. Axiom
checks reported only propositional extensionality, classical choice and
quotient soundness. The interpretation of the formal statements, the
coefficient formula \eqref{eq:expansion} over both fields, the Borel
identification, Section~\ref{sec:applications} and the complex extension
of the list estimate rely on the written proofs.

\section*{AI Use Declaration}

In accordance with the journal's policy on artificial intelligence, the author declares the use of automated reasoning and coding tools during the preparation of this manuscript as follows.

The human author conceived the research objective, directed the overall proof strategy and adversarial verification milestones, and takes full responsibility for the mathematical correctness of the manuscript, the alignment of all formal definitions with the classical literature, and the integrity and accuracy of all bibliographic citations. Prior to submission, the human author reviewed and verified the mathematical arguments in the final manuscript and audited the top-level formal problem statements.

During the research process, large language models and automated coding tools (OpenAI GPT-6.3 Astra / Codex) were employed under human supervision to assist with literature cross-checking, LaTeX drafting, finite counterexample testing, and proof exploration---specifically assisting in developing and refining the ordinal Haar construction and Walsh frequency-splitting argument (Sections~2--3 and Appendix~A), the forest estimates and exponent iteration (Sections~4--5), and the multi-input and extension arguments (Sections~6--8 and Appendix~B). These tools also assisted in generating the accompanying Lean~4 formalization, whose kernel validity was independently verified without custom axioms using \texttt{Lean~4.33.0}, \texttt{Lean4Lean}, \texttt{con-leche}, and \texttt{con-ron}.

\end{document}